\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amssymb,amsmath,amsthm,booktabs,array,tikz,placeins}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\hypersetup{pdftitle={Finite cyclic covers of the M\"obius group amalgamate freely over rotations},pdfauthor={Dave Goel}}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}
\newcommand{\PP}{\mathbb P^1}
\DeclareMathOperator{\Diff}{Diff}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\amalgam}[1]{\mathop{\ast}\limits_{\T,\,#1}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheoremstyle{questions}{8pt}{6pt}{\itshape}{}{\bfseries}{}{\newline}{}
\theoremstyle{questions}
\newtheorem{question}[theorem]{Open Question}
\title[Cyclic covers of the M\"obius group]{Finite cyclic covers of the M\"obius group\\ amalgamate freely over rotations}
\author{Dave Goel}
\date{}
\dedicatory{\normalfont\footnotesize First version: December 12, 2026. This version: December 12, 2026.}
\begin{document}
\begin{abstract}
We give an independent proof of the circle amalgam theorem of Dalthorp
and Pickrell. The finite cyclic covers of the M\"obius group acting on
the circle generate their free product amalgamated over rotations.
We exhibit a word with distinct parameters at a repeated level for
which four outputs are possible, but analytic continuation from
any one reaches only two. This split leaves a step in the degree
argument of the fourth arXiv version unjustified for general words.
Our proof uses the genera and branch values of curves associated
with subwords. We deduce that, on the line, the
universal covering group and the affine group with positive rational
slopes generate their free product amalgamated over translations.
\end{abstract}
\maketitle

\section{Introduction}
Lift M\"obius transformations to the circle through the covering maps
$v\mapsto v^m$, requiring consecutive covering degrees to differ.
If none of the lifts is a rotation, can their composition be one?
We prove that the answer is no, even when the same degree occurs many times.

Write $S^1=\partial\D$, where $\D$ is the open unit disk, and identify
$\PSL(2,\R)$ with the group of holomorphic automorphisms of $\D$.
For each integer $m\ge1$ let $G_m$ consist of the continuous circle maps $f$ satisfying
\begin{equation}\label{eq:lift}
                 f(v)^m=M(v^m),\qquad M\in\Aut(\D).
\end{equation}
We call $m$ the \emph{level} of the lift. Each lift is an orientation-preserving real analytic
diffeomorphism, and each $M$ has $m$ such lifts. All the groups $G_m$
contain the group $\T$ of rotations. In \eqref{eq:lift}, $f\in\T$ precisely
when $M(0)=0$.

\begin{theorem}[Dalthorp--Pickrell {\cite[Theorem~8]{DPv}}]\label{thm:circle}
The homomorphism induced by the inclusions
\[
            \amalgam{m\ge1}G_m\ \longrightarrow\ \Diff^\omega_+(S^1)
\]
is injective. Here all copies of $\T$ in the free product are identified.
\end{theorem}

Thus a nonempty word $f_r\cdots f_1$, with $f_j\in G_{m_j}\setminus\T$
and $m_j\ne m_{j+1}$, cannot act as a rotation. We compose from right to
left and list the levels in the order in which a point visits them.

Dalthorp and Pickrell~\cite{DP,DPv} call the group generated by the
$G_m$ the group of \emph{diffeomorphisms of finite type}.
In the subsequent CIRM problem list on foliations and diffeomorphism
groups~\cite{NY}, Triestino recalls Tsuboi's question whether two distinct
levels generate their free product amalgamated over rotations
\cite[\S8.4, Question~8.6]{NY}. Restricting Theorem~\ref{thm:circle}
to those two factors gives an affirmative answer.

We prove the presentation without a degree formula. Our argument
uses the finiteness of the automorphism group of a curve of genus
at least two. Section~\ref{sec:example} explains the need to
distinguish one component from the full correspondence.
The comparison concerns the preprint~\cite{DPv} and the accepted
manuscript~\cite{DPa} only.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, font=\small]
\definecolor{excluded}{RGB}{164,39,32}
\definecolor{proved}{RGB}{0,100,68}
\node at (3.65,2.57) {Outputs at $x=1$ grouped by analytic continuation for levels $(2,4,2)$};
\foreach \shift in {0,7.3}{
 \begin{scope}[xshift=\shift cm]
 \coordinate (A) at (-26.56505:1.17);
 \coordinate (B) at (-63.43495:1.17);
 \coordinate (C) at (153.43495:1.17);
 \coordinate (D) at (116.56505:1.17);
 \draw[black!65] (0,0) circle (1.17);
 \draw[black!40,very thin] (-1.29,0)--(1.29,0) (0,-1.29)--(0,1.29);
 \ifdim\shift pt=0pt
 \node[font=\bfseries\small] at (0,2.04) {Before\quad Formula (3.1) in \cite{DPv}};
 \draw[excluded,line width=1pt,dashed] (0,0) circle (1.34);
 \node[align=center,text=excluded] at (0,-2.15) {Predicted degree four\\[-1pt]\scriptsize Would require one orbit};
 \else
 \node[font=\bfseries\small] at (0,2.04) {After\quad Example~\ref{ex:split}};
 \draw[proved,line width=2pt] (D)--(A);
 \draw[proved,line width=1.8pt,densely dashed] (C)--(B);
 \node[align=center,text=proved] at (0,-2.15) {Two orbits of two\\[-1pt]\scriptsize Degree two on each component};
 \fi
 \foreach \pt/\direction/\name in {A/right/u,B/below/v,C/left/{-u},D/above/{-v}}{
  \fill (\pt) circle (2pt) node[\direction,inner sep=8pt] {$\name$};
 }
 \end{scope}
}
\end{tikzpicture}\space\space
\caption{Applying \cite[(3.1)]{DPv} to the word of
Example~\ref{ex:split}, with two different level-$2$ parameters,
gives four. A single orbit would be necessary for degree four
on a connected component. Each chord joins two outputs interchanged
by continuation along a loop in the punctured $x$-sphere based at
$1$. The germ taking $1$ to $u$ can reach only $u$ and $-v$.}\label{fig:fiber}
\end{figure}

\begin{table}[!t]
\centering\small
\caption{The two actions and the degree calculation.}\label{tab:scope}
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.20\linewidth}
 >{\raggedright\arraybackslash}p{.35\linewidth}
 >{\raggedright\arraybackslash}p{.37\linewidth}@{}}
\toprule
 & Before & After\\
\midrule
Circle action & All levels in \cite[Theorem~8]{DPv}
 & Independent proof of the same presentation (Theorem~\ref{thm:circle})\\
Degree over $x$ in Figure~\ref{fig:fiber} & Applying \cite[(3.1)]{DPv} with distinct level-$2$ parameters gives four
 & Two on each component (Example~\ref{ex:split})\\
Line action & Injectivity anticipated for slopes generated by $2,3$ in \cite[\S5, (9)]{KMM}
 & Deduced for all positive rational slope subgroups from the presentation in \cite[Theorem~8]{DPv}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{An application to the line}
Use the covering $x\mapsto e^{2\pi i x}$ and let $P$ be the universal
covering group of $\PSL(2,\R)$, realized by all lifts of $G_1$ to $\R$.
The lifts of rotations are all translations $T_t(x)=x+t$. If
$\Lambda\le\R_{>0}$ is a multiplicative subgroup, write
$A_\Lambda=\R\rtimes\Lambda$ for the maps $x\mapsto\lambda x+t$ with
$\lambda\in\Lambda$. Its intersection with $P$ consists of the translations,
since each element of $P$ commutes with unit translation.

\begin{theorem}[Line action]\label{thm:line}
For every subgroup $\Lambda\le\Q_{>0}$, the natural homomorphism
\[
             P\ast_{\R} A_\Lambda\ \longrightarrow\ \Diff^\omega_+(\R)
\]
is injective, where the amalgamation identifies all translations.
\end{theorem}

Theorem~\ref{thm:line} follows from the circle presentation by clearing
the denominators of the finitely many scales in a word. Thus the
reduction in Section~\ref{sec:line} applies equally to the statement
of \cite[Theorem~8]{DPv}.

In his work on foliated cobordism, Tsuboi~\cite{Tsu} used the
map in Theorem~\ref{thm:circle} to construct a homomorphism on
relative homology~\cite[\S2]{KMM}. For their real analytic caps,
Kitano, Mitsumatsu and Morita~\cite[\S5, (9)]{KMM} consider
\[
\rho:\ \widetilde{\PSL}(2,\R)\ast_\R(\R\rtimes Z_{(2,3)})
          \longrightarrow \Diff^\omega_+(\R).
\]
Here the first factor is $P$, the common $\R$ acts by translations,
and $Z_{(2,3)}=\langle 2,3\rangle$ acts by $x\mapsto 2^j3^k x$
for $j,k\in\mathbb Z$. The authors describe $\rho$ as
“presumably injective”~\cite[p.~10]{KMM}. Theorem~\ref{thm:line}
proves this for their map.

\FloatBarrier
\section{The degree of a word}\label{sec:example}
We use the numbering of \cite{DPv}. In both that version and the
accepted manuscript~\cite{DPa}, Proposition~3 is on pp.~14--15,
Theorem~8 on p.~18 and Lemma~3 with (3.1) and (3.3) on p.~19.
The two passages quoted below agree verbatim on p.~20 of both texts.

For an algebraic circle diffeomorphism $w=\sigma(x)$, Proposition~3 gives a
connected surface with projections $Z_\sigma,W_\sigma$. Its proof
takes the quotient of the universal cover of the punctured sphere
by the subgroup of loops preserving the chosen output germ.
Two continuations therefore give the same sheet precisely when
their output germs agree. The resulting compact surface is the
normalization of the component selected by the germ, with field
$\C(x,w)$. A curve retaining all intermediate roots may cover it
with higher degree.

For $\sigma=\phi_{m_r}(b_r)\cdots\phi_{m_1}(b_1)$ in the notation
of \cite[(0.1)]{DPv}, where $0<|b_j|<1$ and $m_j\ne m_{j+1}$,
\cite[Lemma~3, (3.1)]{DPv} gives the degree of each projection as
\[
               \frac{\prod_{j=1}^{r}m_j}
                    {\prod_{j=1}^{r-1}\gcd(m_j,m_{j+1})}.
\]
We index parameters by occurrence. In \cite[Lemma~3]{DPv} they are
written $w_{i_j}$ for letters of level $i_j$. We read these as
independent parameters, since Remark~8 compares parameters even
at equal levels and the proof of Theorem~8 treats arbitrary reduced
words. The example below disproves the degree formula in that
generality. If instead one requires a single parameter per level,
Lemma~3 would not cover the words needed for Theorem~8.

\begin{example}\label{ex:split}
Take levels $(2,4,2)$ and parameters $(1/2,-1/4,i/2)$ in order.
For the convention $s\mapsto(s+\bar b)/(1+bs)$ of \cite[(0.1)]{DPv}
the three projected transformations are
\[
 A(s)=\frac{2s+1}{s+2},\qquad B(s)=\frac{4s-1}{4-s},\qquad
 C(s)=\frac{2s-i}{2+is}.
\]
Write $x,w$ for the input and output and $t$ for the square of
the point just before the last letter. We have
\[
 t^2=B\bigl(A(x^2)^2\bigr)=x^2\frac{5x^2+4}{4x^2+5},\qquad w^2=C(t).
\]
Substituting $t=(2w^2+i)/(2-iw^2)$ gives
\[
        5\bigl[(x^2+2)w^2+i(2x^2+1)\bigr]^2=18i x^2 w^2.
\]
Put $c=3(1+i)/\sqrt5$. Every germ therefore satisfies one of
\begin{equation}\label{eq:two}
           (x^2+2)w^2+i(2x^2+1)=\pm c xw.
\end{equation}
Each factor gives degree at most two over $\C(x)$. Conversely,
$\C(x,w)$ contains $t/x$, whose square has simple zeros at
$x=\pm 2i/\sqrt5$. Thus the degree is exactly two. The two quadratics
are distinct and irreducible over $\C(x)$.

At $x=1$ the first two lifts of \cite[(0.1)]{DPv} both fix $1$ and
the third sends $1$ to $u=(2-i)/\sqrt5$. Substitution in
\eqref{eq:two} selects the plus sign, with roots $u,-v$ for
$v=(1-2i)/\sqrt5$. The other sign gives $-u,v$. Each irreducible
quadratic has transitive monodromy on its two roots, giving exactly
the two orbits in Figure~\ref{fig:fiber}.
\end{example}

All four outputs are allowed by \cite[(3.3)]{DPv}, in agreement
with the count $2\cdot4\cdot2/(2\cdot2)=4$. After counting possible
values the proof of Lemma~3 concludes, “Thus the degree for (3.3)
is given by (3.1).” In the proof of Theorem~8 a word followed by
a rotation is assumed to be the identity. Outside the elementary
case the authors infer that “the degree of the left hand side is
not equal to $1$” \cite[p.~20]{DPv}. But equality on the circle
identifies only the chosen germ with the identity. The count leaves
open whether its component could have degree one. The example
shows why a separate argument is needed even though neither of
its own components has degree one.

\subsection{Strategy of the proof}
We induct on the number of distinct levels. Cut a hypothetical cyclically reduced
relation at every occurrence of its smallest level $a$. In coordinates
$v^a$ each cut is an ordinary M\"obius map. Between cuts we have words
on fewer levels, which we call gaps. Each gap defines an algebraic curve
by its two end coordinates.

There are two reasons for choosing the smallest level. A peak inside
each gap forces its curve to have positive genus. Moreover, the two
curves on opposite sides of a cut together give genus at least two,
even in the exceptional case where each has genus one. Thus if there
are at least two gaps, the field generated by all the powered endpoints
on the cycle has genus at least two and only finitely many automorphisms.

Choose a shortest arc generating this field. Removing either end gap
gives an automorphism at that end of the complementary path.
Section~\ref{sec:path} excludes such a pair of actions by induction
on path length. The difficulty is to control steps that change an end
action without shortening the path.

\section{Curves between successive letters of least level}
\label{sec:gaps}
We use function fields of one variable over $\C$. By the curve of
a field we mean its smooth projective model. A nonconstant element
of the field is a map from this curve to $\PP$. We call the genus
of the curve the genus of the field. We use the Riemann--Hurwitz
formula and finiteness of the automorphism group of a curve of
genus at least two, in their usual complex forms~\cite{FK}.

\subsection{Branches on the circle}
Given levels $m_1,\ldots,m_r$ and $M_j\in\Aut(\D)$, consider the
projective curve in $(\PP)^{r+1}$ given by
\begin{equation}\label{eq:chain}
          v_j^{m_j}=M_j(v_{j-1}^{m_j}),\qquad 1\le j\le r .
\end{equation}
A choice of lifts in \eqref{eq:lift} specifies a circle graph on this
curve. We call the $v_j$ the original coordinates to distinguish them
from their powers.

\begin{lemma}\label{lem:circle}
Every component of \eqref{eq:chain} maps onto each coordinate line.
If one coordinate is on $S^1$, all are. Near such a tuple any coordinate
is a local parameter, and the graph extends along $S^1$ in either
direction of travel to a sequence of circle diffeomorphisms.
After raising the two endpoint coordinates to positive integer powers,
each local graph can still be parametrized by either powered endpoint.
\end{lemma}
\begin{proof}
Fix any coordinate and solve outwards in both directions. Each step
is a base change of a finite power map, so the projection is finite.
The $r$ equations in dimension $r+1$ leave every component of
dimension at least one. Hence none lies in a point fiber, and each
projects onto the whole line by projectivity.

Powers and disk automorphisms carry circle points to circle points,
as do all their inverse branches there. They are locally invertible
on the circle and preserve its orientation. As $v_{j-1}$ winds once
around $S^1$, the right side of \eqref{eq:chain} winds $m_j$ times.
Every chosen root returns to its starting point and winds once,
with positive angular derivative. Iterate this argument, replacing
$M_j$ by $M_j^{-1}$ for the reverse direction. The last assertion
follows from local invertibility of powers away from zero and infinity.
\end{proof}

In particular, on passing to the normalized image of the powered
endpoints, we may lift a small boundary arc to any sheet of the
original component. This is a local assertion. A full circuit in a
powered coordinate can permute the original roots.

\subsection{The induction hypothesis}
For a finite nonempty set $S$ of levels we prove injectivity for
the amalgam of the $G_m$ with $m\in S$. A singleton requires no
proof. Assume injectivity for every smaller set and put $a=\min S$.
In the coordinate
$z=v^a$ a level-$a$ nonrotation acts by a disk automorphism moving
zero. We call any $J\in\Aut(\D)$ with $J(0)\ne0$ a \emph{connector}.

A \emph{gap} is a nonempty reduced word of nonrotations with levels
in $S\setminus\{a\}$. To any component of its chain we associate the
\emph{gap field}
\[
               K=\C(v_0^a,v_r^a).
\]
Its two displayed generators, in order, are its endpoints. The
induction hypothesis gives uniqueness of reduced forms up to
intermediate rotations for the maps in a gap. We will use this
uniqueness only on $S\setminus\{a\}$. For the normal form theorem
for amalgamated products see~\cite[Chap.~I]{Serre}.

\begin{lemma}[Intermediate powers]\label{lem:powers}
Set $m_0=m_{r+1}=a$ and $g_j=\gcd(m_j,m_{j+1})$ for
$0\le j\le r$. Then
\[
                  u_j=v_j^{g_j}\in K\qquad(0\le j\le r).
\]
In particular the following equations hold inside $K$:
\begin{equation}\label{eq:power}
           u_j^{m_j/g_j}
            = M_j\bigl(u_{j-1}^{m_j/g_{j-1}}\bigr)
                  \qquad(1\le j\le r).
\end{equation}
\end{lemma}
\begin{proof}
Let $F=\C(v_0,\ldots,v_r)$ on the chosen component and $d=[F:K]$.
Take a small arc on the curve of $K$ above a generic value of
$v_0^a$ on the circle, avoiding the branch locus of the map from
the curve of $F$. By Lemma~\ref{lem:circle} the $d$ sheets
over this arc give sequences of circle maps. Compare any two of
them, denoting the second by primes. For the two ends we have
$v'_0=\rho_0v_0$, $v'_r=\rho_rv_r$, where $\rho_0,\rho_r$ are
constant $a$-th roots of unity. We use the same symbol for a unit
complex number and the corresponding rotation.

Let $f_1,\ldots,f_r$ and $f'_1,\ldots,f'_r$ be the maps on these
sheets. The identity
\[
               f'_r\cdots f'_1\rho_0=\rho_r f_r\cdots f_1
\]
holds on an arc and hence on the whole circle. By induction it holds
in the abstract amalgam of the higher levels. In
$f'_r\cdots f'_1\rho_0 f_1^{-1}\cdots f_r^{-1}$ the middle product
$f'_1\rho_0 f_1^{-1}$ must be a rotation. Otherwise the word obtained
by combining these three factors is reduced and cannot equal
$\rho_r$. Repeating from the middle out gives rotations
\[
         \rho_j=f'_j\rho_{j-1}f_j^{-1},\qquad v'_j=\rho_j v_j,
\]
ending with the prescribed $\rho_r$.

Both lifts at step $j$ project to the same $M_j$. It follows that
\[
        M_j(\rho_{j-1}^{m_j}s)=\rho_j^{m_j}M_j(s).
\]
Evaluation at $s=0$ gives $\rho_j^{m_j}=1$, since $M_j(0)\ne0$.
Since $M_j$ is injective, $\rho_{j-1}^{m_j}=1$ as well. Including the
two end conditions, we get $\rho_j^{g_j}=1$ for all $j$.
Thus $u_j$ takes the same germ on all $d$ sheets. Its average
$\Tr_{F/K}(u_j)/d$ lies in $K$ and agrees with $u_j$ on an arc,
hence everywhere. Equation~\eqref{eq:power} now follows from
\eqref{eq:chain}.
\end{proof}

\subsection{The genus and the two endpoint projections}
For $b\in\D\setminus\{0\}$ write $b^*=1/\bar b$. A disk automorphism
commutes with this reflection across $S^1$.

\begin{lemma}\label{lem:genus}
A gap field has positive genus. If it has genus one, the branch
values of each endpoint projection are
\[
                    b,\ -b,\ b^*,\ -b^*
\]
for some $b\in\D\setminus\{0\}$ depending on the endpoint. Every
point in each of these four fibers has ramification index two.
\end{lemma}
\begin{proof}
Consider the first strict local maximum $n=m_j$ of
$a,m_1,\ldots,m_r,a$. It exists since consecutive levels are
distinct and all interior levels exceed $a$. Up to the first
maximum the levels strictly increase. Write
\[
 A=n/g_{j-1},\qquad B=n/g_j,\qquad U=u_{j-1},\qquad V=u_j.
\]
Both $A$ and $B$ are at least two. By Lemma~\ref{lem:powers}, $K$
contains the field of the curve
\[
                     V^B=M_j(U^A).
\]
The right side has $A$ simple zeros and $A$ simple poles, all
finite and nonzero. Eisenstein's criterion at one zero gives
degree $B$ over $\C(U)$. The cover is totally ramified at the
$2A$ zeros and poles and unramified elsewhere. Its genus $g$
therefore satisfies
\[
             2g-2=-2B+2A(B-1),\qquad g=(A-1)(B-1).
\]
Riemann--Hurwitz gives positive genus for $K$ as well.

If $K$ has genus one, then $A=B=2$ and the map to the peak curve
is unramified. Each neighboring level is a multiple of $n/2$
strictly below $n$, hence equal to $n/2$. The map $U$ on the peak
curve has the four asserted branch values, the square roots of
$M_j^{-1}(0)$ and $M_j^{-1}(\infty)$. The unramified cover preserves
the entire description, including the index at every point of each
fiber.

We carry this description to the left endpoint. Suppose that
$m=m_i$ lies on the increasing part with $m_{i+1}=2m$ and
$m'=m_{i-1}<m$. Put $V_0=u_i=v_i^m$, $U_0=u_{i-1}$ and $L=M_i$.
We know the branch values and indices for $V_0$. To find them
for $U_0$, use
\[
             V_0=L(U_0^e),\qquad e=m/\gcd(m,m')\ge2.
\]
At every point over $U_0=0,\infty$ the index of $V_0$ is $e$ times
that of $U_0$. Elsewhere the indices agree. Since $V_0$ has indices
at most two and $U_0$ is surjective, $e=2$ and $m'=m/2$.
It follows that $U_0$ is unramified over $0,\infty$, while $L(0)$
and $L(\infty)$ are branch values of $V_0$. The two are reflections
of one another. By antipodal symmetry the remaining values are
$-L(0),-L(\infty)$. Their inverse images under $L$ avoid
$0,\infty$, and each has two square roots. These are the four branch
values of $U_0$, with disk pair $\pm\sqrt{L^{-1}(-L(0))}$. Every
point above them has index two because its $V_0$-index is two.

Iterating reaches the exterior level $a$ with first interior level
$2a$, so the final coordinate is $v_0^a$. If the peak was the first
letter, this already followed at the peak. Read the word backwards
from the last peak, using the inverse M\"obius maps, to get the
assertion at $v_r^a$.
\end{proof}

\begin{corollary}[Adjacent gaps]\label{cor:adjacent}
Suppose two gap fields in a common function field have endpoints
$x$ and $J(x)$, respectively, where $J$ is a connector. Then their
compositum has genus at least two.
\end{corollary}
\begin{proof}
If the compositum had genus one, both gap fields would have genus
one and both covering maps would be unramified. The branch values
seen in the common chart would then agree. In the $J(x)$ chart the
two disk values from the second gap have hyperbolic midpoint zero.
Those from the first have midpoint $J(0)$, since disk automorphisms
are hyperbolic isometries. This is impossible. Genus zero is excluded
by Lemma~\ref{lem:genus}.
\end{proof}

This applies to two copies of the same gap. Also, a gap field is
strictly larger than either of its rational endpoint fields.

\section{An automorphism at the end of a gap}\label{sec:move}
Consider a gap with endpoints $y,z$ and orient it from $y$ to $z$.
We will call $y$ the attaching endpoint and $z$ the free endpoint.
The geometric operation in this section is to retrace a suffix of
the gap from $z$, turn at one letter, and travel along a copy of the
suffix to a new endpoint.

A \emph{fold} is a reduced gap whose sequence of projected maps in
travel order has the form
\[
                   N_t^{-1},\ldots,N_1^{-1},D,N_1,\ldots,N_t .
\]
The levels of corresponding inverse maps must agree. All the levels
belong to $S\setminus\{a\}$, and $D$ and all the $N_j$ move zero.
The case $t=0$ is a single letter. This definition requires no
prior gap.

In the next lemma we construct such a fold from a gap with projected
maps $M_1,\ldots,M_r$. For some $0\le i<r$ the new sequence is
\begin{equation}\label{eq:fold}
           M_r^{-1},\ldots,M_{i+2}^{-1},
           \ D,\ M_{i+2},\ldots,M_r .
\end{equation}
Here $D$ has level $m_{i+1}$. The actual lifts are determined by
the branch of the chain.

\begin{lemma}[End action]\label{lem:move}
Let $y,z$ be the endpoints of a gap. Let $Q$ be a function field containing
$y$ and suppose that $E=Q(z)$
is a proper extension of $Q$. There is an automorphism $\sigma$ of $E$
over $Q$ with $\sigma(z)\ne z$ such that either
\begin{enumerate}
\item $\sigma(z)=\lambda z$ for a nonidentity root of unity $\lambda$, or
\item $z,\sigma(z)$ are the powered endpoints of a fold
\eqref{eq:fold} obtained from the given gap. Its central map is
\[
        D=L R_\lambda L^{-1},\qquad L=M_{i+1},\qquad R_\lambda(s)=\lambda s,
\]
where $\lambda=\exp(\mathrm{i}\theta)$ has prime order and
$|\sin(\theta/2)|\ge\sqrt3/2$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use the notation of Lemma~\ref{lem:powers} with
$y=v_0^a$ and $z=v_r^a$. Starting with $Q$, first adjoin $u_0$
by $u_0^{a/g_0}=y$. Then adjoin $u_1,\ldots,u_r$ successively
by \eqref{eq:power}. All these elements belong to $\C(y,z)\subseteq E$,
and $z=u_r^{a/g_r}$, so the tower ends in $E$. Each step is cyclic,
possibly trivial. Indeed all roots of the defining power equation
are constant multiples of one root, and the base contains the roots
of unity. All steps after the last proper extension are trivial,
so that extension has top field $E$. Choose an
automorphism $\sigma$ of prime order $p$ over its preceding field.
It fixes $Q$ and moves $z$, since $E=Q(z)$.

Call a junction $j$ scalar if $\sigma(u_j)/u_j$ is constant. The
constant is then a $p$-th root of unity. If $r$ is scalar we obtain
the first alternative. Otherwise let $i$ be the last scalar junction.
There is at least one, since $u_0^{a/g_0}=y$. Write
\[
 m=m_{i+1},\qquad L=M_{i+1},\qquad
 \sigma(u_i)=\eta u_i,\qquad \lambda=\eta^{m/g_i}.
\]
If $\lambda=1$, \eqref{eq:power} makes $\sigma(u_{i+1})/u_{i+1}$
a root of unity, so $i+1$ would be scalar as well.
Thus $\lambda$ has order $p$. Replacing $\sigma$ by any nonidentity
power preserves the set of scalar junctions, since that power still
generates the same group. Choose the power for which the argument
of $\lambda$ is closest to $\pi$. The absolute half-angle sine is
$1$ for $p=2$ and $\cos(\pi/(2p))$ for odd $p$.

It remains to realize the fold. Choose original coordinates $v_j$
on the given component in a finite extension of $E$ and extend
$\sigma$ to an algebraic closure. The powers $v_i^m$ and $v_{i+1}^m$
belong to $E$, and
\[
        \sigma(v_{i+1})^m
        =L(\lambda v_i^m)=D(v_{i+1}^m).
\]
Consequently the tuple
\[
   v_r,\ldots,v_{i+1},\ \sigma(v_{i+1}),\ldots,\sigma(v_r)
\]
satisfies the chain \eqref{eq:fold}. The middle map $D$ is a
nonidentity elliptic transformation fixing $L(0)\ne0$, so it moves
zero. Its level differs from that of either neighbor, if present.
The chain is reduced and all its levels exceed $a$.

The tuple traces a component, since $v_r$ is nonconstant.
Over a generic circle value of $y$ the original and transformed
chains have the same attaching value. All their coordinates are on
the circle by Lemma~\ref{lem:circle}. The inverse maps in the first
half, the central map and the transformed second half all preserve
orientation on the boundary. On a small arc through this tuple,
Lemma~\ref{lem:circle} extends the individual lifts to nonrotations
of the circle. Their composition thus realizes the fold with powered
endpoints $z,\sigma(z)$. Only the field
$\C(z,\sigma(z))$ is needed in $E$. The auxiliary roots may lie
outside it.
\end{proof}

\section{Paths with two end actions}\label{sec:path}
We keep $S,a$ and the induction hypothesis of Section~\ref{sec:gaps}.
All fields in a path lie in a common function field $F$ over $\C$.
A path of length $k\ge1$ consists of ordered gap fields
$K_j=\C(\ell_j,r_j)$ with
\begin{equation}\label{eq:path}
 \ell_{j+1}=J_j(r_j)\quad(1\le j<k),\qquad
 \ell_1=J_L(z_L),\qquad r_k=J_R(z_R).
\end{equation}
Here $z_L,z_R$ are the exterior coordinates and all $J$'s are
connectors. For $k=0$ we require just $z_R=J(z_L)$ for one connector
$J$. This case represents a single rational field with two charts.

An \emph{end action} at $e=L,R$ consists of an automorphism
$s_e\in\Aut_\C(F)$ together with one of the following data.
\begin{enumerate}
\item A nonidentity rotation $R_e$ such that $s_e(z_e)=R_e(z_e)$.
\item A fold word $W_e$ and a component of its chain whose powered
endpoint field is identified with $\C(z_e,s_e(z_e))$ in $F$,
with the ordered endpoints identified with $z_e,s_e(z_e)$.
\end{enumerate}
In the second case we retain the word, including its levels and
projected maps, as part of the data. Its intermediate coordinates
need not lie in $F$. The fold need not come from a gap of the path.

\begin{proposition}\label{prop:path}
For any path with two end actions as above, the subgroup
$\langle s_L,s_R\rangle$ of $\Aut_\C(F)$ is infinite.
\end{proposition}

We prove the proposition by strong induction on $k$. Suppose that
$H=\langle s_L,s_R\rangle$ is finite. We form a connected diagram
from copies of the path indexed by $H$. Deleting a suitable vertex
will either shorten the path or replace one of its end actions.
Shortening contradicts induction. In the other case we repeat at
the same length, keeping the path and the opposite end data.
Section~\ref{sec:termination} rules out infinite repetition.
We include $k=0$ throughout, since a shortening may leave no gap.

\subsection{Copies of the path}
We write $(hs)(v)=h(s(v))$. A vertex in the diagram records an
occurrence of a field, with specified endpoint coordinates. We keep
distinct occurrences even when their fields agree. An edge identifies
a rational endpoint field in its two incident vertices and records
the change of coordinate. It does not identify their other endpoints.

For $k\ge1$ the copy indexed by $h\in H$ has vertices
$P(h,j)$ carrying $hK_j$, joined consecutively by the $J_j$ of
\eqref{eq:path}. Write $P(h,L)=P(h,1)$ and $P(h,R)=P(h,k)$,
using different ends of the same vertex when $k=1$.
Connect the copies as follows.
\begin{enumerate}
\item At a rotation end $e$ join $P(h,e)$ directly to $P(hs_e,e)$.
The change in gap coordinates from the first to the second is
$J_e R_e J_e^{-1}$. This is a connector because its unique interior
fixed point is $J_e(0)\ne0$.
\item At a fold end $e$ insert a vertex $B(h,e)$ with field
$\C(h(z_e),hs_e(z_e))$ between $P(h,e)$ and $P(hs_e,e)$.
In this order the chart changes are $J_e^{-1}$ on entering the
fold and $J_e$ on leaving it.
\end{enumerate}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 chart/.style={-{Stealth[length=1.7mm]},semithick},
 original/.style={draw,rounded corners=2pt,fill=black!3,minimum width=2.35cm,minimum height=1cm},
 point/.style={circle,draw,fill=black,inner sep=1.6pt}]
 \node[original] (otherL) at (-4.8,0) {$P(hs_L,1)$};
 \node[original] (one) at (0,0) {$P(h,1)$};
 \node[original] (otherR) at (0,-2.15) {$P(hs_R,1)$};
 \draw[rounded corners=2pt,fill=black!3] (3.5,.5) rectangle (6.65,-2.65);
 \node at (5.075,-1.075) {$B(h,R)$};
 \node[anchor=west] at (3.68,0) {$h(z_R)$};
 \node[anchor=west] at (3.68,-2.15) {$hs_R(z_R)$};
 \draw[chart] (one.west) -- ++(-.6,.96) -- node[above] {$J_L R_L J_L^{-1}$} (-6.55,.96) -- (otherL.west);
 \draw[chart,shorten >=3.5pt] (one.east) -- node[above] {$J_R^{-1}$} (3.5,0);
 \draw[chart] (3.5,-2.15) -- node[above] {$J_R$} (otherR.east);
 \node[point] at (3.5,0) {};
 \node[point,fill=white] at (3.5,-2.15) {};
 \node[below=1pt] at (one.south west) {$h(\ell_1)$};
 \node[below=1pt] at (one.south east) {$h(r_1)$};
\end{tikzpicture}\space\space
\caption{A portion of the diagram for $k=1$, with a rotation on the
left and a fold on the right. Each rectangle represents a gap field.
The arrows change charts at a shared endpoint. If $B(h,R)$ is
a leaf of the tree in Section~\ref{sec:leaf} attached at the filled point
$h(z_R)$, its free endpoint is the open point $hs_R(z_R)$.}\label{fig:path}
\end{figure}

For $k=0$ the copy is a single rational vertex $N(h)$ carrying
$\C(h(z_L))=\C(h(z_R))$. Use this vertex at both ends, with the
indicated chart. A rotation edge now joins equal rational fields.
A fold is attached to $N(h)$ and $N(hs_e)$ in the $e$ chart.

The graph is connected. Indeed each copy is connected and the
connections between copies follow the two generators of $H$.
Left multiplication by $g\in H$ sends the copy and insertions at $h$
to those at $gh$. Thus the compositum $E$ of the vertex fields is
$H$-invariant, so both actions restrict to $E$. Each translated
pair of gap endpoints satisfies the same irreducible relation over $\C$ as
the original pair. It therefore gives an isomorphic gap field with
the indicated generators. The lifts to the original chain are
available by Lemma~\ref{lem:circle}, even though its intermediate
coordinates need not lie in $E$.

\subsection{Finiteness of the automorphism group}
For $k\ge1$ the end gap meets either an inserted fold or a translated
end gap across a connector. By Corollary~\ref{cor:adjacent} and
Riemann--Hurwitz, $E$ has genus at least two.

For $k=0$ with two folds, the insertions at $N(1)$ meet across $J$.
If only the left end is a fold, that insertion and its translate by
$s_R$ meet across $J^{-1}R_R J$. If only the right end is a fold,
use $J R_L J^{-1}$. These are again connectors. Finally, if both
actions are rotations, $H$ preserves $\C(z_L)$ and induces a finite
group of disk automorphisms containing $R_L$ and $J^{-1}R_RJ$.
Their centers are distinct. This is impossible, since a finite
group of disk isometries has a common fixed point, for instance the
center of the smallest hyperbolic disk containing an orbit.
In all cases still under consideration $E$ has genus at least two,
so $\Aut_\C(E)$ is finite.

\subsection{Removing a leaf}\label{sec:leaf}
Among connected sets of vertices whose fields generate $E$ choose
one of least cardinality and take a spanning tree on it. If the tree
has at least two vertices, delete a leaf. The other vertices remain
connected and their fields generate a proper subfield $Q$ of $E$
by minimality. The leaf cannot be rational, as its whole field
would already lie in its neighbor. Hence it is a gap. Let $y$ be its
attaching endpoint in the tree and $z$ its other endpoint. The edge
to the neighbor gives $y\in Q$, since a M\"obius change of chart
preserves the rational field. Thus $E=Q(z)$.

If a single vertex generates $E$, it too is a gap by the genus bound.
Take either endpoint as $y$ and put $Q=\C(y)$. This is again a proper
subfield and $E=Q(z)$. In both cases Lemma~\ref{lem:move} supplies
an automorphism $\sigma$ of $E$ fixing $Q$ and moving $z$.
There are two possibilities for the removed gap.

\smallskip
\noindent\emph{An original gap $P(h,j)$.}
If $z=h(\ell_j)$, keep the prefix of copy $h$ ending just before
this gap. The actions at its ends are $hs_Lh^{-1}$ at $h(z_L)$
and $\sigma$ at $h(\ell_j)$. Indeed, when $j>1$ the new right-hand
chart satisfies
\[
                   h(r_{j-1})=J_{j-1}^{-1}\bigl(h(\ell_j)\bigr).
\]
For $j=1$ we have the length-zero path $h(\ell_1)=J_L(h(z_L))$.
If $z=h(r_j)$, keep instead the suffix strictly after the gap,
with actions $\sigma$ and $hs_Rh^{-1}$. For $j<k$ its new left-hand
chart is $h(\ell_{j+1})=J_j(h(r_j))$, and for $j=k$ the length-zero
path is $h(z_R)=J_R^{-1}(h(r_k))$.

In each case the action at the far end is allowed because
\[
               (hs_eh^{-1})(h(z_e))=h(s_e(z_e))
\]
and $h$ fixes the coefficients of the rotation or fold.
The retained path lies in $E$ even if some of its vertices were
outside the chosen tree. The two actions belong to the finite
group $\Aut_\C(E)$ and the path has length strictly less than $k$,
contradicting the induction hypothesis. When $k=0$ there is no
original gap to remove.

\smallskip
\noindent\emph{An inserted gap $B(h,e)$.}
Here $z=g(z_e)$ for $g=h$ or $hs_e$, according to which endpoint
is free. Transport the action back to the original end by setting
\[
           \tau_e=g^{-1}\sigma g,\qquad
           \tau_e(z_e)=g^{-1}\bigl(\sigma(g(z_e))\bigr).
\]
This is an automorphism of $E$, since $H$ preserves $E$.
Conjugation transports the rotation or projected fold just obtained
for $\sigma$ at $g(z_e)$ to one with the same coefficients at $z_e$.
Keep the opposite action restricted to $E$. These two actions generate
a finite group in $\Aut_\C(E)$. We now rebuild the diagram for the
same path inside $E$. We have no reason to expect that the new
translates lie in $Q$. The identity copy still supplies both
exterior coordinates, also when $k=0$. Its new diagram field $E'$
therefore satisfies
\begin{equation}\label{eq:nested}
              \C(z_L,z_R)\ \subseteq\ E'\ \subseteq\ E .
\end{equation}
The proper inclusion $Q\subsetneq E$ gave us $\sigma$. It does
not imply that $E'$ is a proper subfield of $E$.

\subsection{A one-gap example}
Figure~\ref{fig:path} illustrates the alternatives. Suppose the
smallest level is $1$, the original gap is a single letter of
level $3$, the left action is a rotation and the right fold is a
single letter of level $2$. This is a hypothetical diagram.
Deleting an original gap shortens the path to length zero.
For an insertion leaf, $z^2$ is a M\"obius function of $y^2$
and belongs to $Q$. Since $z\notin Q$, the new action sends $z$
to $-z$. Both ends are then rotations and the new length-one
diagram has only original gaps.

\subsection{Why replacements stop}\label{sec:termination}
We need a measure of progress when the field and length stay the
same. Let $d$ be hyperbolic distance in the disk of curvature $-1$.
For a projected map $M$ put $\delta(M)=d(0,M(0))$. At each fold
end take the ordered list of these displacements for the projected
maps of $W_e$. It is palindromic, since $\delta(M^{-1})=\delta(M)$.
Thus we may orient the inserted gap from its attachment to its
free end even if this reverses $W_e$ and replaces $D$ by $D^{-1}$.

Suppose removal of an insertion gives a new fold. Orient the old gap
from its attachment to its free end as in Lemma~\ref{lem:move}.
Read the old gap backwards, starting at the free end. With $i$ the
last scalar junction, this reading and the new fold both begin with
$M_r^{-1},\ldots,M_{i+2}^{-1}$, possibly the empty sequence.
At the next position the old map is $L^{-1}=M_{i+1}^{-1}$
and the new one is $D=L R_\lambda L^{-1}$.
Write $s=\delta(L)>0$ and $\theta=\arg\lambda$. The triangle with
vertices $0,L(0),D(0)$ has two sides of length $s$ and included
rotation angle $\theta$ up to sign. For a half-turn $L(0)$ is the
midpoint and $\delta(D)=2s$. In general the hyperbolic cosine rule gives
\[
 \sinh\!\left(\frac{\delta(D)}2\right)=\sinh(s)|\sin(\theta/2)|,
 \qquad
 \frac{\sinh(\delta(D)/2)}{\sinh(s/2)}
    \ge \sqrt3\cosh(s/2)>1.
\]
Thus $\delta(D)>\delta(L^{-1})$. This position exists in both lists,
so the new list is strictly larger in lexicographic order even if
the fold has become shorter. If the opposite end carries a fold,
its list is unchanged.
If the replacement yields a rotation, all insertions at the chosen
end disappear. Only an insertion there could change the action
again at fixed $k$, so at most two such conversions can occur.

Strict increase alone would not suffice. Suppose there were infinitely
many replacements at this length. By \eqref{eq:nested} each strict
field inclusion lowers the positive integer $[E:\C(z_L)]$.
Eventually the fields are equal to a single $E_*$ of genus at
least two. We claim that now only finitely many lists can occur.

Fix an end $e$ and an automorphism $\tau$ of $E_*$ occurring there.
Choose a place over a generic circle value of $z_e$, unramified
over $z_e$. It determines a germ of the pair
$(z_e,\tau(z_e))$. \emph{Keep this place fixed as the fold varies.}
For a fold realizing this action, let $X$ be the normalization
of the component of its chain \eqref{eq:chain} giving the specified
endpoint pair. The map from $X$ to the curve of $\C(z_e,\tau(z_e))$
is finite and surjective, so the restriction of our place lifts to $X$.
By Lemma~\ref{lem:circle}, $z_e$ is a local parameter at every such
lift. In this common parameter the original endpoint germs are
$a$-th roots of two fixed nonvanishing germs. There are at most
$a^2$ pairs in all, independently of the number of folds.

Each pair determines the output as a germ in the original input,
hence determines the circle diffeomorphism by analytic continuation.
By the induction hypothesis on the higher levels, its reduced
expression is unique up to rotations at the junctions. Multiplying
a lift by rotations on the left and right changes the projected map
by rotations on the same sides, with angles multiplied by the level.
This preserves $\delta$. Each pair therefore determines a single
list. Since $\Aut_\C(E_*)$ is finite, this proves the claim.

After the last conversion to a rotation, infinitely many replacements
would increase the list at one of the two ends infinitely often.
This contradicts finiteness. For $k=0$ there were only insertion
steps or the immediate contradiction for two rotations. For $k>0$
a step at an original gap already contradicted the induction hypothesis.
This proves Proposition~\ref{prop:path}.\qed

\section{Closing the circle}\label{sec:cycle}
\begin{proof}[Proof of Theorem~\ref{thm:circle}]
It remains to complete the induction on the finite set $S$.
By the normal form theorem a nontrivial kernel element can be
conjugated to an element of a factor or to a cyclically reduced
word with at least two letters. Each factor acts faithfully.
A word omitting $a$ is excluded by the induction hypothesis.
Thus suppose there is a cyclically reduced relation containing $a$.

Follow a variable circle point through this relation, retaining its
successive coordinates as algebraic germs in one variable. The last coordinate
equals the first. Take $a$-th powers just before and after every
level-$a$ letter. We obtain a cycle of $n$ gaps, one between each
successive pair of occurrences of $a$, with connectors between them.
All gaps are nonempty by cyclic reduction. Let $F$ be the field
generated over $\C$ by all these powered endpoints. It is a function
field of one variable, since the germs are algebraic over the
rational field of the input and the endpoints are nonconstant.

For $n=1$ a connector makes either endpoint a rational function of
the other, contrary to Lemma~\ref{lem:genus}. For $n\ge2$,
Corollary~\ref{cor:adjacent} gives genus at least two for $F$.
Choose a shortest consecutive arc of gaps whose endpoint fields
together generate $F$. If the arc has $m$ gaps then
\[
                         1\le m\le n-1 .
\]
Indeed, deleting any one gap from the entire cycle retains both
its endpoints through the two adjoining connectors. For $n=2$
the same remaining gap supplies both endpoints.

If $m>1$, removing the first gap of the chosen arc leaves a proper field by
minimality. It contains the attaching endpoint of the removed gap,
and adjoining the exterior endpoint recovers $F$. Lemma~\ref{lem:move}
gives an action there. Return to the full arc and do the same at
its other end. If $m=1$, use the rational field of the opposite
endpoint separately for each removal. Both actions belong to the
finite group $\Aut_\C(F)$.

The complementary arc has $k=n-m\ge1$ gaps. At either end a
connector joins it to the corresponding exterior endpoint of the
chosen arc. It is therefore a path with the two forbidden end
actions of Proposition~\ref{prop:path}. This contradiction completes
the finite induction. Every word uses only finitely many levels,
so the finite case proves the theorem.
\end{proof}

\section{Rational dilations}\label{sec:line}
\begin{proof}[Proof of Theorem~\ref{thm:line}]
Write $S(q)(x)=qx$ for $q>0$. Both factors act faithfully.
If a nontrivial element of the kernel existed, cyclic reduction
would give a word alternating between nontranslations in $P$ and
affine maps of slope different from one. Cyclically conjugate it
to put a $P$ letter on the right. Writing
$\lambda x+b=S(\lambda)T_{b/\lambda}(x)$ absorbs each translation
into the next $P$ factor on its right, which remains a nontranslation.
We obtain the identity
\[
 W=S(\lambda_n)g_n\cdots S(\lambda_1)g_1=1,\qquad
        g_j\in P\setminus\R,\quad \lambda_j\in\Lambda\setminus\{1\}.
\]
The function $g_j(x)-x$ is continuous and $1$-periodic, hence bounded.
Consequently $W(x)=(\lambda_n\cdots\lambda_1)x+O(1)$ as
$x\to+\infty$. The product of the slopes is one, so $n\ge2$.

Record the scale just before each $g_j$ by putting
\[
        q_1=1,\qquad q_{j+1}=\lambda_j q_j,\qquad q_{n+1}=1 .
\]
Consecutive scales are distinct, including $q_n$ and $q_1$.
The maps $h_j=S(q_j)^{-1}g_jS(q_j)$ satisfy $h_n\cdots h_1=W$,
since $S(q_{j+1})S(q_j)^{-1}=S(\lambda_j)$ and
$S(q_n)^{-1}=S(\lambda_n)$.

Choose a positive integer $d$ such that $m_j=dq_j$ is integral for
all $j$. We conjugate the whole identity by $S(d)^{-1}$ on the left
and $S(d)$ on the right in the ambient group of line diffeomorphisms.
There is no need for $d$ to belong to $\Lambda$. For example, the
slopes $2/3,2/3,9/4$ give scales $1,2/3,4/9$ and, with $d=9$,
levels $9,6,4$.

The new factors are $F_j(x)=g_j(m_jx)/m_j$. The identities
\[
       F_j(x+1)=F_j(x)+1,\qquad m_j F_j(x)=g_j(m_jx)
\]
show that $F_j$ descends modulo one to a circle map $f_j\in G_{m_j}$,
projecting to the M\"obius map induced by $g_j$.
If $f_j$ were a rotation, $F_j(x)-x$ would take values in a single
coset of $\mathbb Z$. By continuity it would be constant, making
$g_j$ a translation. Thus $f_n\cdots f_1$ is a nonempty reduced
word acting trivially, contrary to Theorem~\ref{thm:circle}.
\end{proof}

\clearpage
\section{Discussion}
The presentation concerns relations in the generated group. Its
closure is the subject of Question~8.5 in \cite[\S8.4]{NY}.
See Triestino~\cite[\S3.6]{Tr} for the group in circle dynamics
and Henriksson~\cite{Hen} for a recent preprint on analytic density.

Theorem~\ref{thm:circle} gives uniqueness of a reduced expression
up to rotations between successive letters. Finding the expression
is a different problem. Dalthorp and Pickrell~\cite[Question~1]{DPv}
ask how to recognize and factor a map of finite type. Our proof
starts with a word and recovers certain powers of its intermediate
coordinates from the endpoints. A recognition procedure would
have to start with the map itself, without knowing which levels occur
in the word.

On the line, the only use of rationality was to put finitely many
scales into integral levels by a single change of variable. Since
the first scale equals one, an irrational scale rules out such a
change. In fact, for irrational $q$ the coordinates $e^{2\pi i x}$
and $e^{2\pi i qx}$ satisfy no polynomial relation. Distinct
monomials give exponentials of distinct frequencies, which are
linearly independent. Thus the algebraic curves used above are
no longer available in these coordinates.

\begin{question}[Real dilations]
Is the natural action of
$P\ast_{\R}(\R\rtimes\R_{>0})$ on the line faithful?
\end{question}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\end{document}